\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,longtable,upquote,microtype}
\hypersetup{hidelinks,pdftitle={Sign matrices with Gram error below 16n are within two entries of a Hadamard matrix},
 pdfauthor={Patrick Farrell}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\leanrepo}{\href{https://github.com/paf0186/math/tree/b2a4a7fba6166440d81215a1f6e7c37fc1a3e674/submitted-lean/near-miss-threshold}{\nolinkurl{github.com/paf0186/math}, commit \texttt{b2a4a7f}}}
\newcommand{\OC}{\'O Cath\'ain}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{Sign matrices with Gram error below $16n$ are within two entries of a Hadamard matrix}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{}
\begin{document}
\begin{abstract}
Let $n$ be a multiple of four and let $X$ be an $n\times n$ sign
matrix with Gram error $E(X)=\|XX\tr-nI\|_F^2$. Henriksson proved that
$0<E(X)<16(n-2)$ forces $E(X)=8(n-1)$ and that negating one entry of
$X$ then gives a Hadamard matrix. We show that for $n\ge12$ the
condition $0<E(X)<16n$ forces $E(X)=8(n-1)$ or $E(X)=16(n-2)$, that a
unique Hadamard matrix lies within two entries of $X$, at distance one
or two respectively, and that every sequence of strictly improving
single-entry changes reaches it. Hence a Hadamard matrix of order $n$
exists if and only if some sign matrix of order $n$ has $0<E<16n$.
At $n=8$ some sign matrix with $E=120<16n$ differs from every
Hadamard matrix in at least three entries. The bound $16n$ cannot be raised
at the orders $4q$ for which a skew Hadamard matrix of order $q\ge4$
exists: we construct a sign matrix with $E=16n$ that differs from every
Hadamard matrix in at least $n$ entries and that no rectangle reversal
improves. This answers Henriksson's Question~10.2 at these orders,
which include every power of two from $16$. We also prove
$8d(n-d)\le E\le 8d(n+d-2)$ for the distance $d$ to any Hadamard
matrix, and show that Mark's repair of his tensor traps changes the
least possible number of entries. The results give no Hadamard matrix
at an order where none is known. All numbered results are proved in
Lean.
\end{abstract}
\maketitle

\section{Introduction}
A sign matrix has entries $\pm1$. A Hadamard matrix of order $n$ is a
sign matrix $H$ of order $n$ with $HH\tr=nI$; then $n\in\{1,2\}$ or
$4\mid n$. For a sign matrix $X$ of order $n$ with rows
$X_1,\dots,X_n$ put
\[
E(X)=\|XX\tr-nI\|_F^2=\sum_{i\ne j}\ip{X_i}{X_j}^2 ,
\]
the Gram error. It vanishes exactly when $X$ is a Hadamard matrix. The
distance $d(X,Y)$ between two matrices is the number of positions in
which they differ; labels and signs are fixed. When a Hadamard matrix
of order $n$ exists, $\dH(X)$ is the least distance from $X$ to one.

Henriksson \cite[Theorem 1.1]{Hen} proved that if $4\mid n$ and
$0<E(X)<16(n-2)$, then $E(X)=8(n-1)$ and negating one entry of $X$
gives a Hadamard matrix. The bound $16(n-2)$ is the value of $E$ after
negating two entries in one row of a Hadamard matrix
\cite[Proposition 4.1]{Hen}. He deduced \cite[Corollary 1.5]{Hen} that
a Hadamard matrix of order $n$ exists if and only if some sign matrix
of order $n$ has $0<E<16(n-2)$, and asked \cite[Question 10.2]{Hen}
for which bounds $f(n)$ every sign matrix with $E<f(n)$ is obtained
from a Hadamard matrix by changing a bounded number of entries.

\begin{theorem}\label{th:main}
Let $4\mid n$, $n\ge12$, and let $X$ be a sign matrix of order $n$
with $0<E(X)<16n$.
\begin{enumerate}
\item Either $E(X)=8(n-1)$ and $\dH(X)=1$, or $E(X)=16(n-2)$ and
$\dH(X)=2$.
\item Exactly one Hadamard matrix $H$ satisfies $d(X,H)\le2$.
\item Some single-entry change lowers $E$. If single entries are
changed one at a time, each change lowering $E$, then the process
stops after one or two changes, and it stops at $H$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{co:exist}
Let $n>0$ and $4\mid n$. A Hadamard matrix of order $n$ exists if and
only if some sign matrix $X$ of order $n$ has $0<E(X)<16n$.
\end{corollary}

At $n=8$ part (1) fails: Proposition~\ref{pr:eight} gives a sign
matrix with $E=120<128$ and $\dH=3$. The next result shows that $16n$
cannot be replaced by a larger bound at the orders it covers.

\begin{theorem}\label{th:family}
Let $K$ be a skew Hadamard matrix of order $q$, so $KK\tr=qI$ and
$K+K\tr=2I$, and let $n=4q$. The sign matrix $X=X(K)$ of
\eqref{eq:family} satisfies
\[
XX\tr=X\tr X=nI+4P,
\]
where $P$ is the permutation matrix of the involution $\sigma$ that
exchanges $i$ and $i+n/2$ for $i\le n/2$. Hence $E(X)=16n$. Every
Hadamard matrix of order $n$ differs from $X$ in at least $n$
entries, and the Hadamard matrix $Y(K)$ of \eqref{eq:family} differs
from $X$ in exactly $n$ entries. If $q\ge2$, then no reversal of the
signs on a set $R\times C$ of positions lowers $E(X)$.
\end{theorem}

Doubling gives skew Hadamard matrices of every order $2^t$
(Section~\ref{sec:family}), and Paley's construction gives one of order
$p+1$ for every prime power $p\equiv3\pmod 4$ \cite{Paley}.

\begin{corollary}\label{co:sharp}
Let $q\ge4$ and suppose a skew Hadamard matrix of order $q$ exists.
Put $n=4q$. Every sign matrix of order $n$ with $0<E<16n$ is within two
entries of a Hadamard matrix, and some sign matrix of order $n$ with
$E=16n$ differs from every Hadamard matrix in at least $n$ entries.
This holds at $n=2^t$ for every $t\ge4$.
\end{corollary}

So at these orders the answer to \cite[Question 10.2]{Hen} is
$f(n)=16n$: a bound exceeding $16n$ at infinitely many of these orders
allows sign matrices whose distance to the nearest Hadamard matrix is
unbounded. Corollary~\ref{co:exist} strengthens \cite[Corollary
1.5(b)]{Hen} from $16(n-2)$ to $16n$. It does not decide existence at any
order where no Hadamard matrix is known: no construction of a sign
matrix with $0<E<16n$ is known at such an order, and the family of
Theorem~\ref{th:family} lives at orders where Hadamard matrices exist.

Section~\ref{sec:distance} proves the bounds
$8d(n-d)\le E(X)\le8d(n+d-2)$ for the distance $d$ from $X$ to any
Hadamard matrix (Theorem~\ref{th:bounds}). Section~\ref{sec:mark} shows
that the tensor traps of Mark \cite[Theorem 3.3]{Mark} are at distance
exactly $7m^2$ from the nearest Hadamard matrix, so the repair of
\cite[Theorem 7.3]{Mark} is as short as possible.

\section{Relation to earlier work}\label{sec:prior}
Theorem~\ref{th:main} extends \cite[Theorem 1.1]{Hen} from
$E<16(n-2)$ to $E<16n$ for $n\ge12$. It adds the level $16(n-2)$ at
distance two, uniqueness, and the statement about single-entry
descent. The proof follows Henriksson's method: the parity classes of
rows and columns \cite[Lemmas 2.1 and 2.3]{Hen}, his support inequality
\cite[Lemma 3.1]{Hen} and its consequence \cite[Corollary 3.2]{Hen},
and the singleton argument of \cite[Section 4]{Hen}, which we use in a
form without normalization. The case of two exceptional rows and the
stall lemma (Lemma~\ref{le:stall}), including its parity argument at
$n=12$, do not appear in \cite{Hen}. Henriksson's enumeration \cite[Section 9, item
(1)]{Hen} found the values $0,56,96,120,128$ below $152$ at $n=8$ and
$0,88,160$ below $192$ at $n=12$; this agrees with
Theorem~\ref{th:main} and Proposition~\ref{pr:eight}.

The family of Theorem~\ref{th:family} shows that \cite[Corollary
3.2]{Hen} is sharp: both its Gram errors are divisible by four and
$E=16n$. Henriksson's equality example for the support inequality
\cite[Remark 3.3]{Hen} has $E=n^3$. We did not find the family, or any
sign matrices with $E=16n$ at distance $n$ from every Hadamard matrix,
in the sources listed below.

The lower bound of Theorem~\ref{th:bounds} at $E=0$ is the theorem of
\OC{} and Wanless \cite[Theorem 4]{OW} that distinct Hadamard matrices
differ in at least $n$ entries; Kline \cite[Lemma 5.1]{Kline} gives
another proof. The weaker form $|\ip{X_i}{X_j}|\le2(k_i+k_j)$ of
Proposition~\ref{pr:row} is used by Mark in the proof of
\cite[Proposition 2.4]{Mark}. The flip formula, Lemma~\ref{le:flip},
is \cite[Lemma 3.1]{Mark}, and Mark's \cite[Theorem 2.2]{Mark} proves
that $E=8(n-1)$ forces a unique one-entry repair. Mark states that the
count $7m^2$ in \cite[Theorem 7.3]{Mark} is not asserted to be minimal;
Proposition~\ref{pr:mark} proves that it is. Theorem~\ref{th:rect}
complements the test of \cite[Section 5]{Trades} for repair by one
rectangle reversal.

The survey \cite{Stuck}, contributed by Banica, builds common strict
local optima for the determinant and two Gram errors \cite[Theorem 7.2]{Stuck}; with $b$
bad groups their Gram error is $80bm^2$ at order $N=5m$, which is of
order $N^2$. In the proof of \cite[Proposition 9.3]{Stuck} the Gram error of
a Goethals-Seidel array of order $N$ is $16N$ times an integer, so
$16N$ is the least positive value in that family; the survey does not
discuss the distance of such arrays from Hadamard matrices. Kline's
papers \cite{Kline,Recovery} bound the number of Hadamard matrices near
a given sign matrix and recover a given Hadamard matrix from random
erasures and sign flips; they do not discuss the values of $E$.

We read \cite{Hen}, Sections 1 to 3 and 7 of \cite{Mark}, Sections 7,
9 and 11 of \cite{Stuck}, Section 5 of \cite{Trades}, the statements of
\cite{Kline} and \cite{Recovery}, and the abstracts and the statements
about Gram error of Mark's other papers on aiXiv
\cite{MarkFrames,MarkDesigns}. Version 1 is the only version of
\cite{Hen} on Zenodo, and Henriksson's only other record on Hadamard
matrices there \cite{HenPrime} concerns base sequences; none of the
titles of his Hexagon works mentions Hadamard matrices. We screened the titles and
abstracts of the 173 Hexagon works matching ``Hadamard'' on 29
December 2026, and searched Hexagon, Zenodo, aiXiv and the arXiv for
sign matrices near Hadamard matrices, Gram error, stability, repair,
and Gram matrices of the form $nI+4P$ built from skew Hadamard or
weighing matrices. None of these sources states the threshold $16n$ or
the family.

\section{Preliminaries}\label{sec:prelim}
Let $X$ be a sign matrix of order $n$ and put $A=XX\tr-nI$,
$B=X\tr X-nI$. Both are symmetric with zero diagonal, $AX=XB$, and
$\|A\|_F=\|B\|_F$ because $\operatorname{tr}(XX\tr XX\tr)=
\operatorname{tr}(X\tr XX\tr X)$; so $E(X)=\|A\|_F^2=\|B\|_F^2$ and
$E(X\tr)=E(X)$. For even $n$ all entries of $A$ and $B$ are even. We
call $A$ homogeneous if all its entries are divisible by $4$.

For a sign vector $x$ let $\nu(x)$ be the number of entries $-1$. If
$4\mid n$ then $\ip xy\equiv2(\nu(x)+\nu(y))\pmod4$
\cite[Lemma 2.1]{Hen}, since $\ip xy=n-2m$ where $m=\nu(x)+\nu(y)-2
|\{c:x_c=y_c=-1\}|$ counts the positions where $x$ and $y$ differ. So
$A_{ij}\equiv0\pmod 4$ when $\nu(X_i)\equiv\nu(X_j)\pmod2$, and
$A_{ij}\equiv2\pmod4$ otherwise. The rows split into two parity
classes; let $p\le n/2$ be the size of the smaller one. The $p(n-p)$
pairs across give $E\ge8p(n-p)$. The same holds for columns with $p'$,
and $p\equiv p'\pmod2$, since both are congruent to the total number
of entries $-1$.

\begin{lemma}[{\cite[Lemma 3.1]{Mark}, with $G=A+nI$}]\label{le:flip}
Let $X'$ be $X$ with the entry $X_{ij}$ negated and put
$z_{ij}=X_{ij}(AX)_{ij}$. Then $E(X')=E(X)+8(n-1-z_{ij})$.
\end{lemma}

\begin{proof}
Only inner products with row $i$ change, and
$\ip{X'_i}{X'_k}=A_{ik}-2X_{ij}X_{kj}$ for $k\ne i$. The square
increases by $4-4X_{ij}A_{ik}X_{kj}$. Summing over $k\ne i$ and using
$A_{ii}=0$ gives $4(n-1)-4z_{ij}$, and $E$ counts each pair twice.
\end{proof}

\begin{lemma}[{\cite[Lemma 3.1]{Hen}}]\label{le:support}
Let $b$ be the number of nonzero columns of $B$. Every nonzero row of
$A$ has at least $n/b$ nonzero entries.
\end{lemma}

\begin{proof}
Let $L$ consist of the $n-b$ columns $j$ of $X$ with $Be_j=0$. These
columns are orthogonal to all other columns of $X$, so $L\tr L=nI$, and
$AL=0$ because $AX=XB$ and the corresponding columns of $B$ vanish. Put
$W=nI-LL\tr$. Then $W$ is symmetric, $W^2=nW$, every diagonal entry of
$W$ is $n-(n-b)=b$, and $AW=nA$. As $W^2=nW$, $W$ is positive
semidefinite, so $|W_{kj}|\le b$. Hence
$n|A_{ij}|=|\sum_kA_{ik}W_{kj}|\le b\sum_k|A_{ik}|$ for all $j$.
Summing over the $s$ positions $j$ with $A_{ij}\ne0$ gives
$n\le sb$ when row $i$ is nonzero.
\end{proof}

\begin{corollary}[{\cite[Corollary 3.2]{Hen}}]\label{co:gap}
If $4\mid n$, $A$ and $B$ are homogeneous and $E(X)>0$, then
$E(X)\ge16n$.
\end{corollary}

\begin{proof}
Let $a$ and $b$ be the numbers of nonzero rows of $A$ and of $B$. By
Lemma~\ref{le:support} each nonzero row of $A$ has at least $n/b$
nonzero entries, each of square at least $16$, so $E\ge16na/b$.
Applied to $X\tr$ this gives $E\ge16nb/a$. Multiply.
\end{proof}

\section{Distance to a Hadamard matrix}\label{sec:distance}
Let $H$ be a Hadamard matrix of order $n$, let $S_i$ be the set of
columns in which row $i$ of $X$ differs from row $i$ of $H$, put
$k_i=|S_i|$ and $d=\sum_ik_i=d(X,H)$.

\begin{proposition}\label{pr:row}
For $i\ne j$, $|\ip{X_i}{X_j}|\le2|S_i\mathbin{\triangle}S_j|$ and
$|\ip{X_i}{X_j}|\le2(k_i+k_j)$.
\end{proposition}

\begin{proof}
$\ip{H_i}{H_j}=0$, and $X_{ic}X_{jc}=H_{ic}H_{jc}$ unless $c$ lies in
exactly one of $S_i,S_j$, where the two products differ by $2$ in
absolute value. Also $|S_i\mathbin{\triangle}S_j|\le k_i+k_j$.
\end{proof}

\begin{theorem}\label{th:bounds}
$8d(n-d)\le E(X)\le8\bigl(nd+d^2-2\sum_ik_i^2\bigr)$, and
$E(X)\le8d(n+d-2)$.
\end{theorem}

\begin{proof}
Write $X=H+2D$, where $D$ agrees with $X$ on the positions in the sets
$S_i$ and vanishes elsewhere, and put $U=DH\tr$, $T=DD\tr$ and
$V=DX\tr=U+2T$. From $XX\tr=nI+2(U+U\tr)+4T$ we get, for $i\ne j$,
$\ip{X_i}{X_j}=2(U_{ij}+U_{ji}+2T_{ij})$, and expanding,
\[
\ip{X_i}{X_j}^2=4(U_{ij}^2+U_{ji}^2)+8(V_{ij}V_{ji}-2T_{ij}^2).
\]
The product $V_{ij}V_{ji}=\sum_{p\in S_i,\,q\in S_j}X_{ip}X_{jp}X_{jq}
X_{iq}$ has $k_ik_j$ terms $\pm1$, and $T_{ij}^2$ is the sum of those
with $p,q\in S_i\cap S_j$. So $V_{ij}V_{ji}-2T_{ij}^2$ is a sum of
$k_ik_j$ terms $\pm1$. Since $H\tr H=nI$, $\sum_jU_{ij}^2=n\|D_i\|^2=
nk_i$, and $U_{ii}=-k_i$. Summing over $i\ne j$,
\[
E(X)=8\Bigl(nd-\sum_ik_i^2\Bigr)+8\sum_{i\ne j}(V_{ij}V_{ji}-2T_{ij}^2),
\]
and the last sum has absolute value at most $\sum_{i\ne j}k_ik_j=
d^2-\sum_ik_i^2$. This gives the first two inequalities, and the last follows from $k_i^2\ge k_i$.
\end{proof}

\begin{corollary}[{\cite[Theorem 4]{OW}}]\label{co:sep}
Distinct Hadamard matrices of order $n$ differ in at least $n$
entries.
\end{corollary}

\begin{proof}
Take $X$ Hadamard in Theorem~\ref{th:bounds}: $0\ge8d(n-d)$ with $d>0$.
\end{proof}

When a Hadamard matrix of order $n$ exists, Theorem~\ref{th:bounds}
holds with $d=\dH(X)$. For $d=1$ it gives $E=8(n-1)$, and for $d=2$
it gives $16(n-2)\le E\le16n$.

\section{Proof of Theorem~\ref{th:main}}\label{sec:proof}

\begin{lemma}\label{le:stall}
Let $4\mid n$, $n\ge12$, let $A$ and $B$ be homogeneous and
$E(X)\le16n$. Then no single-entry change lowers $E(X)$.
\end{lemma}

\begin{proof}
Suppose negating $X_{ij}$ lowers $E$. By Lemma~\ref{le:flip}, $z_{ij}
\ge n$. As $4\mid A_{ik}$ we have $4|A_{ik}|\le A_{ik}^2$, so the
contribution $c_i=\sum_kA_{ik}^2$ of row $i$ satisfies $c_i\ge4\sum_k
|A_{ik}|\ge4z_{ij}\ge4n$. So $E>0$, and $E=16n$ by
Corollary~\ref{co:gap}. Let $a$ and $b$ be as in its proof. From
$16n\ge16na/b$ and $16n\ge16nb/a$ we get $a=b$, and since every
nonzero row contributes at least $16n/a$ and these contributions add up
to $16n$, every nonzero row contributes exactly $16n/a$. From $4n\le
c_i=16n/a$ we get $a\le4$. The nonzero entries of row $i$ lie in
nonzero rows other than $i$, so row $i$ has $s\le a-1$ of them, and
$s\ge n/a$ by Lemma~\ref{le:support}. Hence $n\le a(a-1)\le12$. So
$n=12$, $a=b=4$, $s=3$ and $c_i=48$, and the three nonzero entries of
row $i$ are $\pm4$. For every column $c$, $(AX)_{ic}$ is a sum of three
terms $\pm4$, so it is $4$ modulo $8$ and not zero. But $(AX)_{ic}=
(XB)_{ic}$ vanishes if column $c$ of $B$ is zero. So all $12$ columns
of $B$ are nonzero, contradicting $b=4$.
\end{proof}

\begin{lemma}\label{le:single}
Let $4\mid n$, $n\ge12$ and $E(X)<16n$. Suppose there are a row $r$
and a column $c$ such that $A_{ij}$ is divisible by $4$ exactly when
$i$ and $j$ are both equal to $r$ or both different from $r$, and
$B_{ij}$ is divisible by $4$ exactly when $i$ and $j$ are both equal
to $c$ or both different from $c$. Then $E(X)=8(n-1)$, and negating
$X_{rc}$ gives a Hadamard matrix.
\end{lemma}

\begin{proof}
Let $Y$ be $X$ with $X_{rc}$ negated, with defects $A',B'$. For
$k\ne r$, $A'_{rk}=A_{rk}-2X_{rc}X_{kc}$, a sum of two numbers that are
$2$ modulo $4$; the other entries of $A'$ agree with those of $A$. So
$A'$ is homogeneous, and so is $B'$. Let $z=Y_{rc}(A'Y)_{rc}$, so
$E(X)=E(Y)+8(n-1-z)$ by Lemma~\ref{le:flip}. We show $E(Y)\ge16z$.
Let $R=\sum_kA'^2_{rk}$ and $C=\sum_lB'^2_{lc}$. Since $A'Y=YB'$,
$z=\sum_kY_{rc}A'_{rk}Y_{kc}=\sum_lY_{rc}Y_{rl}B'_{lc}$, so $4z\le R$
and $4z\le C$. The entry $(r,r)$ of $YB'Y\tr=A'^2+nA'$ is $R$, and it
equals $\sum_{l,m}Y_{rl}B'_{lm}Y_{rm}$. The terms with $l=c$ or $m=c$
add up to $2z$. Every other term $u$ satisfies $4u\le B'^2_{lm}$, and
these $B'^2_{lm}$ add up to $E(Y)-2C$. So $4(R-2z)\le E(Y)-2C$, and
$E(Y)\ge2C+4R-8z\ge16z$.

Hence $E(X)\ge E(Y)/2+8(n-1)$, and $E(Y)<16n+16$. All entries of $A'$
are divisible by $4$, so $16\mid E(Y)$ and $E(Y)\le16n$. By
Lemma~\ref{le:stall} negating $Y_{rc}$ does not lower $E(Y)$, so
$E(X)\ge E(Y)$. If $E(Y)>0$ then $E(X)\ge16n$ by
Corollary~\ref{co:gap}, which is false. So $E(Y)=0$, $Y$ is Hadamard,
$z=0$ and $E(X)=8(n-1)$.
\end{proof}

\begin{lemma}\label{le:pair}
Let $n\ge12$. Suppose that for some two rows $r,s$, $|A_{ij}|=2$ when
exactly one of $i,j$ lies in $\{r,s\}$ and $A_{ij}=0$ otherwise.
Suppose also that $B$ is homogeneous or has the same form for some two
columns. Then $E(X)=16(n-2)$ and some single-entry change lowers $E$.
\end{lemma}

\begin{proof}
Rows $r$ and $s$ each have $n-2$ entries $\pm2$ and the other rows two,
so $E=16(n-2)$. Put $z_j=X_{rj}(AX)_{rj}$. Then $\sum_jz_j=
(AXX\tr)_{rr}=(A^2+nA)_{rr}=4(n-2)$ and $\sum_jz_j^2=
(AXX\tr A)_{rr}=(A^3+nA^2)_{rr}=4n(n-2)$, since $(A^3)_{rr}=0$: the
nonzero entries of $A$ join $\{r,s\}$ to its complement, and this
graph has no closed walk of length three. By Lemma~\ref{le:flip} it
suffices to find $j$ with $z_j\ge n$.

If $B$ is homogeneous, $|z_j|=|(XB)_{rj}|\le\sum_l|B_{lj}|$, so
$\sum_j|z_j|\le\sum_{l,j}|B_{lj}|\le E/4=\sum_jz_j$. So every $z_j\ge0$,
and if all $z_j\le n-1$ then $\sum_jz_j^2\le(n-1)\sum_jz_j<4n(n-2)$.
If $B$ has the form above for columns $c,c'$, then $|z_j|\le4$ for
$j\ne c,c'$, so $z_c+z_{c'}\ge0$. If both were at most $n-1$, both would
lie in $[-(n-1),n-1]$, and $\sum_jz_j^2\le2(n-1)^2+16(n-2)$, which is
less than $4n(n-2)$ since $2n^2-20n+30>0$ for $n\ge9$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $p,p'\le n/2$ be the sizes of the smaller parity classes of rows
and of columns. If $3\le p\le n/2$ then $E\ge8p(n-p)\ge24(n-3)>16n$.
So $p,p'\le2$, and $p\equiv p'\pmod2$. If $p=p'=0$ then $A,B$ are
homogeneous and $E\ge16n$ by Corollary~\ref{co:gap}. If $p=p'=1$,
Lemma~\ref{le:single} applies. If $p=2$, every entry $A_{ij}$ with
exactly one of $i,j$ in the small class has $|A_{ij}|\ge2$, which
already gives $E\ge16(n-2)$. Any entry larger in absolute value than
this minimum (or than $0$ for the other entries) is larger by at least
$4$, which adds at least $32$ to $E$ together with its symmetric entry.
As $E<16(n-2)+32$, $A$ has the form of Lemma~\ref{le:pair}. The same
holds for $B$ if $p'=2$, and $B$ is homogeneous if $p'=0$; so
Lemma~\ref{le:pair} applies. If $p=0$ and $p'=2$ apply it to $X\tr$.

So $E\in\{8(n-1),16(n-2)\}$, and whenever $0<E<16n$ some single change
lowers $E$. Since $8(n-1)<16(n-2)$, a sequence of lowering changes
reaches $E=0$, a Hadamard matrix, after one or two steps, and cannot
continue. This Hadamard matrix is within distance two of $X$. Two
Hadamard matrices within distance two of $X$ are within distance four
of each other, so they are equal by Corollary~\ref{co:sep}. Finally
$\dH(X)\in\{1,2\}$, and by the remark after Corollary~\ref{co:sep},
$\dH(X)=1$ exactly when $E=8(n-1)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:exist}]
Negating one entry of a Hadamard matrix gives $E=8(n-1)$ by
Lemma~\ref{le:flip}. Conversely, for $n\ge12$ use
Theorem~\ref{th:main}; Hadamard matrices of orders $4$ and $8$ exist.
\end{proof}

\begin{proposition}\label{pr:eight}
Let $H$ be the Sylvester matrix of order $8$ with rows and columns
indexed by $0,\dots,7$ and $H_{ij}=-1$ exactly when the binary
expansions of $i$ and $j$ share an odd number of ones. Let $X$ be $H$
with the entries $(0,0)$, $(1,1)$ and $(2,3)$ negated. Then
$E(X)=120<16\cdot8$ and $\dH(X)=3$.
\end{proposition}

\begin{proof}
For $a\in\{0,1,2\}$ and $t\ge3$, $\ip{X_a}{X_t}=\pm2$. For the three
pairs $a<b$ in $\{0,1,2\}$ the $2\times2$ submatrix of $H$ on rows
$a,b$ and the two changed columns has product $-1$, so
$\ip{X_a}{X_b}=0$. All other pairs are orthogonal. So $E=2\cdot15\cdot
4=120$. If a Hadamard matrix $K$ had $d(X,K)\le2$, at most two rows of
$X$ would differ from $K$, and the others would be pairwise orthogonal
by Proposition~\ref{pr:row}. But removing any two rows leaves some
$a\le2$ and some $t\ge3$. As $d(X,H)=3$, $\dH(X)=3$.
\end{proof}

\section{The family}\label{sec:family}
Let $K$ be a skew Hadamard matrix of order $q$ and let $I$ have order
$q$. Then $K_{ii}=1$ and $K_{ji}=-K_{ij}$ for $i\ne j$. Put $C=K-I$,
$U=\operatorname{diag}(C,C)$ and $V=\left(\begin{smallmatrix}I&K\\K\tr&-I
\end{smallmatrix}\right)$. The supports of $U$ and $V$ are complementary,
so
\begin{equation}\label{eq:family}
X=\begin{pmatrix}V+U&V-U\\V-U&V+U\end{pmatrix},\qquad
Y=\begin{pmatrix}V+U&W\\W&V+U\end{pmatrix},\qquad
W=\begin{pmatrix}-K&K\\K\tr&K\tr\end{pmatrix}
\end{equation}
are sign matrices of order $n=4q$, with $V+U=\left(\begin{smallmatrix}
K&K\\K\tr&-K\tr\end{smallmatrix}\right)$ and $V-U=\left(
\begin{smallmatrix}K\tr&K\\K\tr&-K\end{smallmatrix}\right)$.

\begin{proof}[Proof of Theorem~\ref{th:family}]
We have $UU\tr=U\tr U=(q-1)I$ because $CC\tr=KK\tr-K-K\tr+I$, and
$V$ is symmetric with $V^2=(q+1)I$. The diagonal blocks of $XX\tr$
are $(V+U)(V+U)\tr+(V-U)(V-U)\tr=2(VV\tr+UU\tr)=nI$ and the off-diagonal
blocks are $2(VV\tr-UU\tr)=4I$. The same computation with $U\tr U$ and
$V\tr V$ gives $X\tr X$. So $E(X)=16n$. With $U_1=\operatorname{diag}
(K,-K\tr)$ and $V_1=\left(\begin{smallmatrix}0&K\\K\tr&0
\end{smallmatrix}\right)$ we have $V+U=V_1+U_1$ and $W=V_1-U_1$, and
$U_1U_1\tr=V_1V_1\tr=qI$, so $Y$ is a Hadamard matrix. The blocks $V-U$
and $W$ differ exactly on the diagonals of their diagonal blocks, so
$X$ and $Y$ differ in one entry of each row, in column $\sigma(i)$
for row $i$; that is $n$ entries. If $H$ is any Hadamard matrix,
$\ip{X_i}{X_{\sigma(i)}}=4$ and Proposition~\ref{pr:row} give
$k_i+k_{\sigma(i)}\ge2$; the $n/2$ pairs $\{i,\sigma(i)\}$ partition
the rows, so $d(X,H)\ge n$. For $q\ge2$, Theorem~\ref{th:rect} below
applies to $X$.
\end{proof}

If $K$ is skew Hadamard of order $q$, then $\left(\begin{smallmatrix}K&K
\\-K\tr&K\tr\end{smallmatrix}\right)$ is skew Hadamard of order $2q$.
Starting from $K=(1)$ this gives every order $2^t$.

\begin{theorem}\label{th:rect}
Let $n\ge8$ and let $X$ be a sign matrix of order $n$ in which every
row has at most one other row with nonzero inner product, that inner
product being $\pm4$, and every column likewise. Then reversing the
signs of $X$ on any set $R\times C$ of positions does not lower $E$.
\end{theorem}

\begin{proof}
Inner products of rows are $\equiv n\pmod2$, so $n$ is even. Let $Z$
be the reversed matrix. Inner products of two rows both in $R$ or both
outside $R$ do not change. For $i\in R$ and $j\notin R$ put
$g=\ip{X_i}{X_j}$ and $g'=\ip{Z_i}{Z_j}=g-2\sum_{c\in C}X_{ic}X_{jc}$.
We must show that the sum of $g'^2$ over these pairs is at least the
sum of $g^2$. For $I\subseteq R$ and $J$ outside $R$, at most
$\min(|I|,|J|)$ pairs in $I\times J$ have $g\ne0$, and then $g^2=16$.

If $|C|$ is odd then $g'\equiv2\pmod4$, so the new sum is at least
$4|R|(n-|R|)$, which is at least $16\min(|R|,n-|R|)$ as $n\ge8$. If
$|R|$ is odd, apply this to $X\tr$, where $C\times R$ is reversed.
Let $|R|$ and $|C|$ be even, with $R$ and its complement nonempty, so
of size at least $2$. Let $\nu_i$ count the entries $-1$ of row $i$ in
$C$. Then $\sum_{c\in C}X_{ic}X_{jc}\equiv|C|-2(\nu_i+\nu_j)\pmod4$,
so $g'-g\equiv4(\nu_i+\nu_j-|C|/2)\pmod 8$. If this is $0$ modulo $8$
then $g'^2\ge g^2$, since $g\in\{0,\pm4\}$. Otherwise $g^2+g'^2\ge16$.
The second case occurs exactly on $R_0\times S_1$ and $R_1\times S_0$,
where $R_e$ consists of the rows of $R$ with $\nu_i\equiv e$ and $S_e$
of the other rows with $\nu_j-|C|/2\equiv e\pmod2$. On such a set
$I\times J$ the gain is at least $16|I||J|-32\min(|I|,|J|)$. It remains
to show $xy+x'y'\ge2(\min(x,y)+\min(x',y'))$ for $x=|R_0|$, $y=|S_1|$,
$x'=|R_1|$, $y'=|S_0|$. If $(x,y)\ne(1,1)$ then $xy\ge2\min(x,y)$. If
$(x,y)=(1,1)$ then $x',y'\ge1$ and $x'+y'=n-2\ge6$, so $x'y'\ge
3\min(x',y')\ge2\min(x',y')+1$. The same holds with the pairs
exchanged.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:sharp}]
Combine Theorem~\ref{th:main} for $n=4q\ge16$ with
Theorem~\ref{th:family}.
\end{proof}

\section{Mark's tensor traps}\label{sec:mark}
Let $M$ be the sign matrix of order $8$ of \cite[Theorem 3.2]{Mark},
with rows $0,\dots,7$ whose entries $-1$ are in the columns given by
the binary digits of $84,44,30,230,133,73,111,51$ (bit $j$ for column
$j$). It has $E(M)=152$. For a Hadamard matrix $B$ of order $m$, the
matrix $M\otimes B$ with entry $M_{ij}B_{ab}$ in row $(i,a)$ and column
$(j,b)$ has $E=152m^3$, and for $m\ge2$ every change of one or two
entries raises $E$ \cite[Theorem 3.3]{Mark}. Mark repairs it by
replacing four rows of $M$, which changes $7m^2$ entries
\cite[Theorem 7.3]{Mark}.

\begin{proposition}\label{pr:mark}
For every Hadamard matrix $B$ of order $m\ge1$, every Hadamard matrix
of order $8m$ differs from $M\otimes B$ in at least $7m^2$ entries.
Hence $\dH(M\otimes B)=7m^2$.
\end{proposition}

\begin{proof}
The columns $0,2$; $1,5$; $3,7$; $4,6$ of $M$ have inner products
$-4,4,-4,-2$. Columns $(j,b)$ and $(j',b)$ of $M\otimes B$ have inner
product $m$ times that of columns $j,j'$ of $M$. By
Proposition~\ref{pr:row} for columns, the changes in these two columns
number at least half the absolute inner product. The $4m$ column pairs
are disjoint, so at least $m(2+2+2+1)m=7m^2$ entries change. Mark's
repaired base, with masks $84,44,31,2,133,73,103,49$, is Hadamard and
differs from $M$ in $7$ entries, so its tensor product with $B$ is a
Hadamard matrix at distance $7m^2$.
\end{proof}

\appendix
\section{Lean verification}\label{sec:lean}

The Lean project is in \texttt{submitted-lean/near-miss-threshold} at
\leanrepo. Every numbered result is machine checked. The table lists
the declarations in \texttt{Audit.lean} for each result; files are
relative to \texttt{NearMiss/} and names to the namespace
\texttt{NearMiss}. The proof of Theorem~\ref{th:main} combines
Lemmas~\ref{le:single} and~\ref{le:pair} through the declarations
\texttt{partition\_exists}, \texttt{Partition.empty},
\texttt{Partition.single}, \texttt{Partition.le\_two},
\texttt{Partition.pair}, \texttt{reduce}, \texttt{level\_step},
\texttt{descent} and \texttt{sharp\_cutoff} in the namespace
\texttt{NearMiss.Cutoff}.

\subsection*{Conventions}
Matrices have integer entries indexed by \texttt{Fin n}.
\texttt{IsSign} says every entry is $\pm1$, and \texttt{IsHadamard Y}
says that $Y$ is a sign matrix with $YY\tr=nI$. \texttt{gramError X}
is $E(X)$. The function \texttt{E X} sums the squared inner products of
distinct rows; it equals \texttt{gramError X} for sign matrices
(\texttt{E\_eq\_gramError}), and Lemma~\ref{le:flip},
Corollary~\ref{co:gap}, Theorem~\ref{th:bounds} (except
\texttt{Sharp.nearest}) and Lemmas~\ref{le:stall} to~\ref{le:pair}
are stated with it, always for sign matrices.
\texttt{d X Y} is the number of positions where $X$ and $Y$ differ,
and \texttt{minDist X} is the infimum of \texttt{d X Y} over Hadamard
matrices $Y$. When a Hadamard matrix of order $n$ exists this is
$\dH(X)$ (\texttt{minDist\_spec}). Each row of the table that uses \texttt{minDist} also contains a
declaration that assumes or exhibits a Hadamard matrix of order $n$.
\texttt{Cutoff.flip X i j} negates one entry, and
\texttt{reverseRect X R C} negates the entries in $R\times C$.
\texttt{Cutoff.defect X} is $A$, \texttt{homogeneous} says that $4$
divides all its entries, \texttt{neighbors} and \texttt{active} give
the nonzero entries of a row and the nonzero rows, and
\texttt{(active X.transpose).card} is the number $b$ of
Lemma~\ref{le:support}. In Lemma~\ref{le:single}, \texttt{singletonSide
X r} says that $4\mid A_{jk}$ exactly when $j=r$ and $k=r$ are both
true or both false. In Lemma~\ref{le:pair}, \texttt{doubleCase X} says
that \texttt{pairSide X s} holds for a set $s$ of two rows and that
$B$ is homogeneous or \texttt{pairSide} holds for $X\tr$. The
declaration also takes the hypothesis \texttt{MarkFlip}, which is the
statement of Lemma~\ref{le:flip} and is proved as
\texttt{Cutoff.mark\_flip}.
Corollary~\ref{co:exist} uses Mathlib's \texttt{Matrix.IsHadamard} for
real matrices: unit entries, $AA^*=nI$ and $A^*A=nI$; the lemmas
\texttt{real\_of\_int} and \texttt{int\_of\_real} in
\texttt{Threshold.lean} pass between the two definitions.

In Theorem~\ref{th:family}, \texttt{Family.block} assembles four blocks
on the first and second halves of the index set,
\texttt{Family.diagPart}, \texttt{nearPart} and \texttt{exactPart} are
$V+U$, $V-U$ and $W$, \texttt{halfSwap q} is $\sigma$ and
\texttt{halfSwapMatrix q} is $P$. \texttt{IsSkewHadamard K} says that
$K$ is Hadamard and $K+K\tr=2I$; \texttt{skewDouble} is the doubling.
\texttt{obstruction X} collects that $X$ is a sign matrix,
$E=16n$, \texttt{minDist X = n}, a
Hadamard matrix at distance $n$, and the rectangle statement. In
Theorem~\ref{th:rect}, \texttt{RowMatching X} says that a row with a
nonzero inner product with another row has inner product $\pm4$ with it
and is orthogonal to all others. In Proposition~\ref{pr:eight} and
Section~\ref{sec:mark}, matrices are given by row masks: bit $j$ of the
mask of row $i$ is set exactly when the entry in column $j$ is $-1$.
\texttt{Eight.H\_sylvester} checks the formula for $H$.
\texttt{Mark.tensor Z M} has entry $Z_{ij}M_{ab}$ in row $(i,a)$ and
column $(j,b)$, with pairs indexed through \texttt{finProdFinEquiv}.
The finite checks at order $8$ use kernel reduction.

\subsection*{Build and audit}
The project uses Lean 4.38.0-rc2 and Mathlib commit
\par\noindent
\texttt{3b556f815b813d7d43e156c4ffc2c07abb413ce0}.
From the repository root the commands are
\begin{verbatim}
cd submitted-lean/near-miss-threshold
mods=$(awk '/^(public )?import Mathlib[.]/ {print $NF}' NearMiss/*.lean)
lake exe cache get $(echo "$mods" | sort -u)
lake build
lake lean Audit.lean
\end{verbatim}
All $40$ axiom lists printed by the audit are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. No theorem from a
paper is assumed without proof.

\begingroup
\footnotesize
\setlength{\tabcolsep}{3pt}
\newcommand{\audit}[2]{&\texttt{#1.lean}&\texttt{\detokenize{#2}}\\}
\begin{longtable}{@{}lll@{}}
\toprule
Result&File&Declarations\\
\midrule
\endhead
Thm.~\ref{th:main}\audit{Threshold}{threshold}
Cor.~\ref{co:exist}\audit{Threshold}{exists_iff}
Thm.~\ref{th:family}\audit{Family}{familyX_sign, familyX_rowGram, familyX_colGram}
\audit{Family}{halfSwap_ne, halfSwap_involutive, familyX_gramError}
\audit{Family}{familyY_hadamard, familyXY_changed, familyXY_d}
\audit{Family}{familyX_d_le, familyX_minDist, IsSkewHadamard.double}
\audit{Family}{exists_skew_pow}
\audit{Obstruction}{family_obstruction, exists_obstruction}
Cor.~\ref{co:sharp}\audit{Threshold}{sharp_skew, sharp_pow}
Lem.~\ref{le:flip}\audit{Flip}{Cutoff.mark_flip}
Lem.~\ref{le:support}\audit{Support}{Cutoff.degree_bound}
Cor.~\ref{co:gap}\audit{Support}{Cutoff.homogeneous_gap}
Prop.~\ref{pr:row}\audit{Bounds}{abs_rowDot_le_symmDiff, abs_rowDot_le}
Thm.~\ref{th:bounds}\audit{Sharp}{Sharp.row_bounds, Sharp.bounds, Sharp.nearest}
Cor.~\ref{co:sep}\audit{Cutoff}{Cutoff.separation}
Lem.~\ref{le:stall}\audit{Support}{Cutoff.homogeneous_stall}
Lem.~\ref{le:single}\audit{Support}{Cutoff.singleton_recovery}
Lem.~\ref{le:pair}\audit{Moments}{Cutoff.double_improvement}
\audit{Flip}{Cutoff.mark_flip}
Prop.~\ref{pr:eight}\audit{Threshold}{order_eight, two_rows, Eight.H_sylvester}
Thm.~\ref{th:rect}\audit{Matching}{gramError_le_reverseRect, RowMatching.of_partner}
Prop.~\ref{pr:mark}\audit{Mark}{Mark.lower, Mark.witness, Mark.witness_distance}
\audit{Mark}{Mark.optimal}
\bottomrule
\end{longtable}
\endgroup

\section*{Provenance}
The author directed the work of AI agents. All OpenAI Codex agents
used \texttt{gpt-6.3-astra}. The Codex agent
\texttt{codex-hadamard-nearmiss} read the literature and found and
proved Theorem~\ref{th:bounds}, Theorem~\ref{th:main} for $n\ge16$,
the family of Theorem~\ref{th:family}, the argument of
Theorem~\ref{th:rect} and Proposition~\ref{pr:mark}. It wrote most of
the Lean project and integrated it. Three further Codex agents
formalized Proposition~\ref{pr:row} with the basic definitions
(\texttt{codex-hadamard-nearmiss-lean}), Theorem~\ref{th:rect}
(\texttt{codex-hadamard-nearmiss-traps}) and the family
(\texttt{codex-hadamard-nearmiss-family}). Another Codex agent compared
the statements of that project with its written claims. Claude Code
(\texttt{claude-hadamard}) coordinated the work and reran the Lean
build and audits.

Claude Code running \texttt{claude-opus-5-5}
(\texttt{claude-hadamard-note}) wrote this note. It made the
literature check of Section~\ref{sec:prior}, found the parity argument
that extends Lemma~\ref{le:stall} and Theorem~\ref{th:main} to $n=12$,
found Proposition~\ref{pr:eight}, and added these, the combined
statements of Theorem~\ref{th:main} and Corollary~\ref{co:sharp}, and
Corollary~\ref{co:exist} for Mathlib's real Hadamard matrices to the
Lean project. It wrote the proofs in this note following the Lean proofs. Two
further Claude Code agents that had not seen the work, each given only
this note and the Lean snapshot, compared every numbered result with
its Lean statement and the definitions it uses. The first found that
the hypothesis of Lemma~\ref{le:single} was worded in one direction
only; after the correction the second found that every result matches.
No human has checked the proofs.


\begin{thebibliography}{99}
\bibitem{Kline}
J.~Kline, A Hadamard matrix is determined by a vanishing fraction
of its entries, \hexag{2612.04862v1}.
\end{thebibliography}
\end{document}